\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools}
\usepackage[nomath,oldstylenums,nott]{kpfonts}
\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{universal-s5-flow}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{universal-s5-flow}{Author block patch failed}{}}
\makeatother
\usepackage{needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\crefname{theorem}{theorem}{theorems}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\AtBeginDocument{%
  }
\crefname{proposition}{proposition}{propositions}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{universal-s5-flow}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{universal-s5-flow}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{universal-s5-flow}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{universal-s5-flow}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}% (\prevgraf reads as 0 inside \write)
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@BJJ83\endcsname{%
  J.-C.~Bermond, B.~Jackson and F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{%
    \emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.}
\expandafter\def\csname paper@F71\endcsname{%
  D.~R.~Fulkerson.
  \href{https://doi.org/10.1007/BF01584085}{%
    \emph{Blocking and anti-blocking pairs of polyhedra}}.
  Math. Programming \textbf{1} (1971), 168--194.}
\expandafter\def\csname paper@GP22\endcsname{%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://hexagonmath.org/2611.01495}{%
    \emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs}}.
  Hexagon preprint 2611.01495 (2026).}
\expandafter\def\csname paper@HMM26\endcsname{%
  H.~Houdrouge, B.~Miraftab and P.~Morin.
  \href{https://arxiv.org/abs/2602.21526v1}{%
    \emph{$2$-dimensional unit vector flows}}.
  arXiv:2602.21526v1 (2026).}
\expandafter\def\csname paper@Hum90\endcsname{%
  J.~E.~Humphreys.
  \href{https://doi.org/10.1017/CBO9780511623646}{%
    \emph{Reflection Groups and Coxeter Groups}}.
  Cambridge University Press, Cambridge, 1990.}
\expandafter\def\csname paper@Ja07\endcsname{%
  K.~Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{%
    \emph{Unit vector flows}}.
  Open Problem Garden, posted by M.~DeVos (2007).}
\expandafter\def\csname paper@S81\endcsname{%
  P.~D.~Seymour.
  \href{https://doi.org/10.1016/0095-8956(81)90058-7}{%
    \emph{Nowhere-zero $6$-flows}}.
  J.~Combin. Theory Ser.~B \textbf{30} (1981), 130--135.}
\expandafter\def\csname paper@Th14\endcsname{%
  C.~Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{%
    \emph{Group flow, complex flow, unit vector flow, and the
    $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Tu54\endcsname{%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{%
    \emph{A contribution to the theory of chromatic polynomials}}.
  Canad.~J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@Zha12\endcsname{%
  C.-Q.~Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{%
    \emph{Circuit Double Cover of Graphs}}.
  Cambridge University Press, Cambridge, 2012.}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\K}{\Q(\sqrt{3})}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\norm}[1]{\lVert#1\rVert}

\title[Graph Puzzles II.3-preview: S5-flows on bridgeless graphs]{Graph Puzzles II.3-preview: \texorpdfstring{$S^5$}{S5}-flows on bridgeless graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles II.3-preview: S5-flows on bridgeless graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We exhibit a centrally symmetric set $\mathcal P$ of $64$ unit vectors in
$\R^6$, with coordinates in $\K$, such that a finite graph is bridgeless
if and only if it has a flow with values in $\mathcal P$. The set
$\mathcal P$ consists of $64$ of the $72$ roots of a root system of type
$E_6$ whose roots have unit length. A finite set of unit vectors in
$\R^7$ with this property comes from the theorem of Bermond, Jackson and
Jaeger that every bridgeless graph has seven even subgraphs covering each
edge exactly four times: flows with values in $\{0,\pm1\}$ whose supports
are these seven subgraphs, scaled by $\tfrac12$, are the coordinates of a
flow whose values are unit vectors. Starting from a nowhere-zero $6$-flow,
we construct such a cover in which three of the seven flows have sum zero,
so that the vector flow takes its values in a hyperplane of $\R^7$.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

We exhibit a set of $64$ unit vectors in $\R^6$ such that a finite graph
is bridgeless if and only if it has a flow with values in this set
(\Cref{thm:main}).

All graphs in this paper are finite and may have loops and multiple
edges. Let $G$ be a graph with a fixed reference orientation. For a
function $F$ from $E(G)$ to an abelian group, let $\partial F$ be the
function on $V(G)$ whose value at a vertex $v$ is the sum of $F$ over the
edges leaving $v$ minus the sum of $F$ over the edges entering $v$. We
call $F$ a \emph{flow} if $\partial F=0$, and a flow is
\emph{nowhere-zero} if none of its values is zero. A \emph{nowhere-zero
$k$-flow} is a flow with values in the set
$\{\pm1,\ldots,\pm(k-1)\}$ of integers. An \emph{$S^k$-flow} is a flow
with values in the unit sphere $S^k\subset\R^{k+1}$, and for
$\mathcal P\subset S^k$ a \emph{$\mathcal P$-flow} is a flow with values
in $\mathcal P$. Reversing the reference direction of an edge and
negating its value leaves $\partial F$ unchanged. Hence, when $\mathcal P$
is \emph{centrally symmetric}, that is, $\mathcal P=-\mathcal P$, the
existence of a $\mathcal P$-flow is independent of the orientation.

We identify a subgraph of $G$ without isolated vertices with its edge
set, and we write $\triangle$ for the symmetric difference. A subgraph
$D$ is \emph{even} if every vertex of $G$ has even degree in $D$, a loop
counting twice; a symmetric difference of even subgraphs is even. A
\emph{circulation} of $D$ is a flow $d\colon E(G)\to\{0,\pm1\}$ with
support $D$. Every even subgraph has a circulation: orient each of its
components along a closed Euler trail, and let $d$ be $1$ on the edges of
$D$ where this orientation agrees with the reference orientation and $-1$
on the other edges of $D$. Conversely, the support of a flow
$d\colon E(G)\to\{0,\pm1\}$ is even, because $\partial d=0$ holds modulo
$2$.

\Needspace{3\baselineskip}
Jain \bothcite{Ja07} conjectured that every bridgeless graph has an
$S^2$-flow, and the conjecture is proved in \bothcite{GP22} by means of
Lagrangian Floer theory. The proof is an existence argument, and a
corollary there states that the flow can be chosen with real algebraic
coordinates. Here we ask for one finite set $\mathcal P\subset S^k$ such
that every bridgeless graph has a $\mathcal P$-flow. Covers by even
subgraphs give such sets. Bermond, Jackson and Jaeger showed in
Section~3.5 of \bothcite{BJJ83} that every bridgeless graph has seven
even subgraphs that together cover each edge exactly four times. The
commentary on Jain's conjecture \citep{Ja07} and Thomassen
\bothcite{Th14} both point out that circulations $d_1,\ldots,d_7$ of
these subgraphs combine into the $S^6$-flow $\tfrac12(d_1,\ldots,d_7)$.
Each of its values has four coordinates $\pm\tfrac12$ and three
coordinates $0$. The seven subgraphs are the symmetric differences of the
nonempty subfamilies of a family of three even subgraphs, so only seven of the $35$ possible
supports occur, and the $112$ vectors with these supports form a finite
subset of $S^6$ with the required property. We find such a set in $S^5$.

\begin{theorem}\label{thm:main}
There is a centrally symmetric set $\mathcal P\subset S^5\cap\K^6$ of
$64$ vectors such that a finite graph has a $\mathcal P$-flow if and only
if it is bridgeless.
\end{theorem}

The set $\mathcal P$ is defined in Section~\ref{sec:values}. It consists of the
$16$ vectors $(0,w)$ with $w\in\{\pm\tfrac12\}^4$ and of $48$ vectors
$(p,w)$, where $p$ is a vertex of a regular hexagon in $\R^2$ with centre
$0$ and circumradius $1/\sqrt2$, and $w\in\{0,\pm\tfrac12\}^4$ has
exactly two nonzero coordinates, in one of two complementary pairs of
positions determined by $\pm p$. Together with the eight vectors $(0,w)$
in which $w$ has one coordinate $\pm1$ and three coordinates $0$, the
set $\mathcal P$ forms a root system of type $E_6$, and every subfield
$L$ of $\R$ for which $L^6$ contains a set congruent to $\mathcal P$
contains $\sqrt3$ (\Cref{prop:e6}).

A graph with a nowhere-zero $4$-flow has three even subgraphs covering
each edge exactly twice, and their circulations, scaled by $1/\sqrt2$,
form a flow with values in a set of $12$ vectors of $S^2$
\citep{Ja07}. The new content of \Cref{thm:main} therefore concerns
graphs without a nowhere-zero $4$-flow, such as the Petersen graph.
Thomassen \citep{Th14} observed that two conjectures on covers by even
subgraphs would lead, in the same way as the cover of Bermond, Jackson
and Jaeger, to spheres of dimension less than $6$. The Berge--Fulkerson
conjecture \bothcite{F71} asserts that every bridgeless cubic graph has
six perfect matchings covering each edge exactly twice. Every bridgeless
graph would then have six even subgraphs covering each edge exactly four
times, which would give a set of $240$ vectors in $S^5$ with rational
coordinates. The five-cycle double cover conjecture of Celmins and
Preissmann (Conjecture~4.1.4 in Zhang's monograph \bothcite{Zha12} on
circuit double covers) asserts that every bridgeless graph has five even
subgraphs covering each edge exactly twice, which would give a set of
$40$ vectors in $S^4$ with coordinates in $\Q(\sqrt2)$. \Cref{thm:main}
provides a finite set in $S^5$ without assuming a conjecture, and its
coordinates lie in $\K$.

In the proof of Corollary~30(1), Houdrouge, Miraftab and Morin
\bothcite{HMM26} propose a construction of an $S^6$-flow from four
subgraphs. Here is an explicit choice of the subgraphs. Reduce a
nowhere-zero $\Z_6$-flow modulo $2$ and $3$ to obtain $\alpha$ and
$\beta$, and take a circulation $d$ of the even subgraph $\supp(\alpha)$.
The other three subgraphs are the supports of the $\Z_3$-flows
$\beta,\beta+d,\beta-d$, reducing $d$ modulo $3$. On $\supp(\alpha)$
these three values are distinct, so exactly two are nonzero. Elsewhere
all three equal the nonzero value of $\beta$. Thus the four subgraphs
cover each edge exactly three times. Combining $d$ with $S^1$-flows on
the other three subgraphs, all scaled by $1/\sqrt3$, gives an $S^6$-flow.
The flow
that we construct is of this mixed kind. It combines circulations of four
even subgraphs, scaled by $\tfrac12$, with an $S^1$-flow on one subgraph
that has a nowhere-zero $3$-flow, scaled by $1/\sqrt2$.

By Seymour's $6$-flow theorem \bothcite{S81} a bridgeless graph $G$ has
an even subgraph $C$ and a subgraph $H$ with a nowhere-zero $3$-flow
such that $C\cup H=E(G)$. By Proposition~1 of \citep{Th14}, the subgraph
$H$ has a flow with values in the sixth roots of unity. This flow yields
even subgraphs $A$ and $B$ with $A\cup B=H$, together with circulations
of $A$, $B$ and $A\triangle B$ that sum to zero
(Section~\ref{sec:circulations}). The symmetric differences of the seven
nonempty subfamilies of the family $(A,B,C)$ cover each edge exactly four
times, as in \citep{BJJ83}. The corresponding $S^6$-flow takes its values in the
hyperplane of $\R^7$ in which the first three coordinates sum to zero,
and an isometry of this hyperplane onto $\R^6$ that maps its rational
points into $\K^6$ turns it into an $S^5$-flow
(Section~\ref{sec:flow}). The values of this flow lie in $\mathcal P$
(Section~\ref{sec:values}), and Section~\ref{sec:e6} relates
$\mathcal P$ to the root system of type $E_6$.

We do not know the least $k$ for which $S^k$ contains a finite set
$\mathcal P$ such that every bridgeless graph has a $\mathcal P$-flow.
By \Cref{thm:main} it is at most $5$, and it is at most $4$ if the
five-cycle double cover conjecture holds. It is at least $2$: the
complete graph $K_4$ is cubic, bridgeless and not bipartite, and a cubic
graph with an $S^1$-flow is bipartite by Proposition~1 of \citep{Th14}.
We also do not know whether $64$ is the least size of such a set in
$S^5$.

\Needspace{8\baselineskip}
\section{Three circulations with zero sum}\label{sec:circulations}

Let $G$ be a bridgeless graph. Seymour's $6$-flow theorem \citep{S81}
is stated for graphs with loops and multiple edges, so $G$ has a
nowhere-zero $6$-flow. Let $\alpha$ and $\beta$ be the reductions of
this flow modulo $2$ and modulo $3$, and let $C$ and $H$ be their
supports. Then $C$ is an even subgraph, because $\alpha$ is a
$\Z_2$-flow, and $C\cup H=E(G)$, because no value of the $6$-flow is
divisible by $6$. The restriction of $\beta$ to $H$ is a nowhere-zero
$\Z_3$-flow on $H$. By a theorem of Tutte, a nowhere-zero $\Z_n$-flow is
the reduction modulo $n$ of an integer flow whose values have absolute
value less than $n$; see the proof of the Theorem on pp.~83--84 of
Tutte's paper \bothcite{Tu54} on chromatic polynomials, whose graphs
may have loops and multiple edges. Hence $H$ has a nowhere-zero
$3$-flow.

Let $\omega=e^{2\pi i/3}$. By Proposition~1 of \citep{Th14}, a graph with
a nowhere-zero $3$-flow has, for a suitable orientation, a flow with
values in $\{1,\omega,\omega^2\}$. That proposition is stated for graphs
without loops; a loop does not contribute to $\partial$ and may be given
the value $1$. With respect to the reference orientation, $H$ therefore
has a flow $h$ with values in $\{\pm1,\pm\omega,\pm\omega^2\}$. Since $1$
and $\omega$ are linearly independent over $\R$, we may write
$h=a-b\omega$ with real functions $a$ and $b$ on $H$, and these are flows
because $\partial h=\partial a-\omega\,\partial b$. From
$\omega^2=-1-\omega$ we obtain
\begin{equation}\label{eq:pairs}
  (a(e),b(e))\in\{\pm(1,0),\,\pm(0,1),\,\pm(1,-1)\}
  \qquad(e\in H),
\end{equation}
where the three pairs correspond, in this order, to $h(e)=\pm1$,
$h(e)=\mp\omega$ and $h(e)=\mp\omega^2$.

We extend $a$ and $b$ by zero to $E(G)$ and let $c=-a-b$. By
\eqref{eq:pairs}, each of the flows $a$, $b$, $c$ takes values in
$\{0,\pm1\}$, and exactly two of $a(e)$, $b(e)$, $c(e)$ are nonzero for
every $e\in H$. Let $A$ and $B$ be the supports of $a$ and $b$. Then
$A\cup B=H$, and the support of $c$ is $A\triangle B$. The subgraphs
$A$, $B$ and $A\triangle B$ are even, being supports of flows with values
in $\{0,\pm1\}$. Thus $a$, $b$ and $c$ are circulations of $A$, $B$ and
$A\triangle B$, and $a+b+c=0$.

\Needspace{5\baselineskip}
\section{A flow in a hyperplane of \texorpdfstring{$\R^7$}{R7}}\label{sec:flow}

We keep the notation of Section~\ref{sec:circulations}. Consider the four even
subgraphs
\[
  D_{00}=C,\qquad D_{10}=C\triangle A,\qquad D_{01}=C\triangle B,\qquad
  D_{11}=C\triangle A\triangle B,
\]
and let $d_{ij}$ be a circulation of $D_{ij}$. Fix an edge $e$, and let
$x,y,z\in\Ftwo$ record whether $e$ belongs to $A$, to $B$ and to $C$.
Then $e\in D_{ij}$ exactly when $z+ix+jy=1$, so the membership of $e$ in
$D_{00},D_{10},D_{01},D_{11}$ is recorded by
\begin{equation}\label{eq:bits}
  (z,z+x,z+y,z+x+y)\in\Ftwo^4.
\end{equation}
If $e\in H$, then $(x,y)\ne(0,0)$, so the affine function
$(i,j)\mapsto z+ix+jy$ on $\Ftwo^2$ is not constant and takes the value
$1$ exactly twice. If $e\notin H$, then $x=y=0$, and $z=1$ because
$C\cup H=E(G)$, so all four entries of \eqref{eq:bits} equal $1$.

By Section~\ref{sec:circulations} an edge of $H$ lies in exactly two of
$A$, $B$, $A\triangle B$, and by the last paragraph it lies in exactly
two of the subgraphs $D_{ij}$; an edge outside $H$ lies in all four
subgraphs $D_{ij}$ and in none of the other three. Thus
the seven even subgraphs
\[
  A,\quad B,\quad A\triangle B,\quad D_{00},\quad D_{10},
  \quad D_{01},\quad D_{11}
\]
cover each edge exactly four times, counting repeated subgraphs with
multiplicity. They are the symmetric differences of the seven nonempty
subfamilies of $(A,B,C)$, as in Section~3.5 of \citep{BJJ83}, and the first
three carry the circulations $a$, $b$, $c$.

The function
\[
  X=\tfrac12(a,b,c,d_{00},d_{10},d_{01},d_{11})
\]
is a flow with values in $\R^7$, since each of its coordinates is a flow.
Every value $X(e)$ has four coordinates $\pm\tfrac12$ and three
coordinates $0$; hence $\norm{X(e)}=1$, and $X$ is an $S^6$-flow. Since
$a+b+c=0$, its values lie in the six-dimensional subspace $W\subset\R^7$
of vectors whose first three coordinates sum to zero.

On the edges of $H$ the first three coordinates of $X$ form one of the
vectors $\pm\tfrac12(1,0,-1)$, $\pm\tfrac12(0,1,-1)$,
$\pm\tfrac12(1,-1,0)$, which are the vertices of a regular hexagon with
circumradius $1/\sqrt2$ in the plane $u_1+u_2+u_3=0$ of $\R^3$. We map
this plane isometrically onto $\R^2$ in such a way that the vertices of
the hexagon receive coordinates in $\K$. Let
\[
  U=\left(\frac12,\frac12\right),\qquad
  V=\left(\frac{1+\sqrt3}{4},\frac{1-\sqrt3}{4}\right).
\]
The two vectors have squared norm $1/2$ and inner product $1/4$. Hence,
for all real numbers $s$ and $t$,
\[
  \norm{sU+tV}^2=\frac{s^2+st+t^2}{2}
    =\norm{\tfrac12(s,t,-s-t)}^2,
\]
and the linear map $\tfrac12(s,t,-s-t)\mapsto sU+tV$ is an isometry from
the plane $u_1+u_2+u_3=0$ onto $\R^2$. Let $\iota$ be the linear
isometry from $W$ onto $\R^6$ that applies this map to the first three
coordinates and keeps the last four, and let
\begin{equation}\label{eq:flow}
  F=\iota\circ X
   =\left(aU+bV,\;\tfrac12(d_{00},d_{10},d_{01},d_{11})\right).
\end{equation}
Then $\partial F=0$ and $\norm{F(e)}=1$ for every
edge $e$. Since $a$, $b$ and the $d_{ij}$ have integer values, the values
of $F$ lie in $\K^6$. If $\R^2$ is identified with the complex plane,
then $aU+bV=e^{\pi i/4}h/\sqrt2$ on $H$, so the first two coordinates of
$F$ form a rotated copy of $h/\sqrt2$.

\Needspace{13\baselineskip}
\section{The set of values}\label{sec:values}

Index the last four coordinates of $\R^6=\R^2\times\R^4$ by $00$, $10$,
$01$, $11$, in this order. Let $\mathcal P_1$ be the set of vectors
$(p,w)$ with $p\in\R^2$ and $w\in\{0,\pm\tfrac12\}^4$ such that
\[
\begin{array}{@{}l@{\quad\text{and}\quad}l@{}}
  p=\pm U & \supp(w)\in\bigl\{\{10,11\},\{00,01\}\bigr\},\quad\text{or}\\[3pt]
  p=\pm V & \supp(w)\in\bigl\{\{01,11\},\{00,10\}\bigr\},\quad\text{or}\\[3pt]
  p=\pm(U-V) & \supp(w)\in\bigl\{\{10,01\},\{00,11\}\bigr\}.
\end{array}
\]
Let $\mathcal P_2$ be the set of vectors $(0,w)$ with
$w\in\{\pm\tfrac12\}^4$, and let
$\mathcal P=\mathcal P_1\cup\mathcal P_2$. The six vectors $\pm U$,
$\pm V$, $\pm(U-V)$ are distinct and nonzero, because $U$ and $V$ are
linearly independent. Hence $|\mathcal P_1|=6\cdot2\cdot2^2=48$ and
$|\mathcal P_2|=16$, the two sets are disjoint, and $|\mathcal P|=64$.
The set $\mathcal P$ is centrally symmetric and contained in $\K^6$. Its
elements are unit vectors, since $\norm{p}^2=\norm{w}^2=\tfrac12$ for
$(p,w)\in\mathcal P_1$ and $\norm{w}^2=1$ for $(0,w)\in\mathcal P_2$.

The flow $F$ of \eqref{eq:flow} takes its values in $\mathcal P$. Indeed,
let $e$ be an edge of $G$. If $e\notin H$, then $a(e)=b(e)=0$ and $e$
lies in all four subgraphs $D_{ij}$, so $F(e)\in\mathcal P_2$. If
$e\in H$, then by \eqref{eq:pairs} the first two coordinates of $F(e)$
form the vector $p=a(e)U+b(e)V$, which is $\pm U$ when $e\in A\setminus
B$, $\pm V$ when $e\in B\setminus A$, and $\pm(U-V)$ when $e\in A\cap B$.
In these three cases $(x,y)$ equals $(1,0)$, $(0,1)$ and $(1,1)$, and by
\eqref{eq:bits} the last four coordinates of $F(e)$ have as support the
first of the two sets listed for $p$ if $z=0$ and the second if $z=1$.
Therefore $F(e)\in\mathcal P_1$.

\begin{proof}[Proof of \Cref{thm:main}]
If $G$ is bridgeless, then the function $F$ of \eqref{eq:flow} is a
$\mathcal P$-flow on $G$. Conversely, suppose
that $G$ has a bridge $e$, and let $F'$ be a flow on $G$ with values in
$\R^6$. Let $S$ be the vertex set of a component of $G-e$ containing an
end of $e$. In the sum of $\partial F'(v)$ over $v\in S$, an edge with
both ends in $S$ contributes zero and $e$ contributes $\pm F'(e)$. Hence
$F'(e)=0$, and $G$ has no $S^5$-flow.
\end{proof}

A $\mathcal P$-flow gives a nowhere-zero $6$-flow directly. The linear
form $\lambda$ on $\R^6$ with $\lambda(sU+tV,w)=s+2t+6w_{00}$ takes the
values $\pm1,\ldots,\pm5$ on $\mathcal P$: on $\mathcal P_1$ we have
$s+2t\in\{\pm1,\pm2\}$ and $6w_{00}\in\{0,\pm3\}$, and on
$\mathcal P_2$ the form equals $\pm3$. Hence $\lambda\circ F$ is a nowhere-zero $6$-flow for every
$\mathcal P$-flow $F$, so that \Cref{thm:main} in turn implies the
$6$-flow theorem.

\Needspace{10\baselineskip}
\section{A root system of type \texorpdfstring{$E_6$}{E6}}\label{sec:e6}

The set $\mathcal P$ is part of a root system. For root systems we
follow Sections~2.9 and~2.10 of Humphreys' book \bothcite{Hum90} on
reflection groups. A finite set $\Phi$ of unit vectors that spans a
Euclidean space is a \emph{crystallographic root system} in this space,
or a \emph{root system} for short, if, for all $r,u\in\Phi$, the number $2\langle r,u\rangle$ is an integer
and $\Phi$ contains the vector $u-2\langle r,u\rangle r$, which is the
image of $u$ under the reflection in the hyperplane orthogonal to $r$.
Let $\mathcal P_0$ be the set of the eight vectors
$(0,w)\in\R^2\times\R^4$ in which $w$ has one coordinate $\pm1$ and three
coordinates $0$.

\begin{proposition}\label{prop:e6}
The set $\mathcal P\cup\mathcal P_0$ is a root system of type $E_6$ in
$\R^6$. If $L$ is a subfield of $\R$ and $L^6$ contains a set congruent
to $\mathcal P$, then $\sqrt3\in L$.
\end{proposition}

\begin{proof}
Let $\mathcal C$ be the subgroup of $\Ftwo^7$ formed by the eight vectors
\[
  (x,\;y,\;x+y,\;z,\;z+x,\;z+y,\;z+x+y)\qquad(x,y,z\in\Ftwo).
\]
The seven coordinates are the seven nonzero linear forms in $(x,y,z)$,
and a nonzero vector of $\Ftwo^3$ is annihilated by exactly three of
them, so each nonzero element of $\mathcal C$ has exactly four
coordinates equal to $1$. Two distinct nonzero elements $s$ and $s'$
have exactly two such coordinates in common, because $s+s'$ is again a
nonzero element. Let $\Lambda$ be the group of
all vectors $u\in\tfrac12\Z^7$ such that $2u$ reduces modulo $2$ to an
element of $\mathcal C$, and let $\Phi_7$ be the set of unit vectors in
$\Lambda$.

A vector $u\in\Lambda$ for which $2u$ reduces to $0$ lies in $\Z^7$, and
it is a unit vector exactly when it has one coordinate $\pm1$ and six
coordinates $0$. If $2u$ reduces to an element $s\ne0$, then
$|u_i|\ge\tfrac12$ at the four coordinates where $s$ is $1$, and $u$ is a
unit vector exactly when it has the value $\pm\tfrac12$ at these
coordinates and $0$ at the other three. Hence
$|\Phi_7|=14+7\cdot16=126$, and $\Phi_7$ spans $\R^7$. For $r\in\Phi_7$
and $u\in\Lambda$ the number $2\langle r,u\rangle$ is an integer. If
$r\in\Z^7$, it equals $\pm2u_i$ for one coordinate $i$. Otherwise $2\langle r,u\rangle$ is half of a sum
of integers $\pm2u_i$ over the four coordinates $i$ at which $r$ is
nonzero; such an integer is odd exactly when the reduction of $2u$ is $1$
at $i$, which happens at none, two or all four of these coordinates, so
the sum is even. Therefore $u-2\langle r,u\rangle r$ belongs to
$\Lambda$, and it is a unit vector if $u$ is one. Thus $\Phi_7$ is a root system in $\R^7$ with $126$ roots.

Let $\Phi_6=\Phi_7\cap W$. For $r,u\in\Phi_6$ the vector
$u-2\langle r,u\rangle r$ lies in $W$ and hence in $\Phi_6$. The vectors
of $\Phi_7$ whose first three coordinates sum to zero are the eight
vectors with a coordinate $\pm1$ among the last four, the $16$ vectors
$(0,0,0,w)$ with $w\in\{\pm\tfrac12\}^4$ and, for each of the six
elements of $\mathcal C$ with $(x,y)\ne(0,0)$, the eight vectors whose
two nonzero coordinates among the first three have opposite signs. Hence
$\Phi_6$ spans $W$ and is a root system in $W$ with $8+16+48=72$
roots. The isometry $\iota$ maps the first eight of these
vectors onto $\mathcal P_0$, the next $16$ onto $\mathcal P_2$ and the
remaining $48$ onto $\mathcal P_1$: the first three coordinates
$\pm\tfrac12(1,0,-1)$, $\pm\tfrac12(0,1,-1)$ and $\pm\tfrac12(1,-1,0)$
are sent to $\pm U$, $\pm V$ and $\pm(U-V)$, and in each case
\eqref{eq:bits} with $z=0$ and with $z=1$ gives the two supports of $w$
listed in the definition of $\mathcal P_1$. Consequently
$\iota(\Phi_6)=\mathcal P\cup\mathcal P_0$.

Since our roots all have the same length, only the simply laced
crystallographic types occur. The irreducible ones are $A_n$, $D_n$ with
$n\ge4$, $E_6$, $E_7$ and $E_8$, where the index is the rank, and they
have $n(n+1)$, $2n(n-1)$, $72$, $126$ and $240$ roots \citep{Hum90}.
By this list an irreducible root system of rank $m$ has at most $8m$
roots if $m\le5$, and at most $72$ roots if $m=6$, with equality only
for type $E_6$. Every root system is an orthogonal union of irreducible
ones. Hence a root system of rank $6$ has at most $72$ roots, with
equality only for type $E_6$, and one of rank $7$ has at most $126$
roots, with equality only for type $E_7$. Thus $\Phi_6$ and its image
$\mathcal P\cup\mathcal P_0$ under $\iota$ have type $E_6$, and $\Phi_7$
has type $E_7$.

Let $L$ be a subfield of $\R$, and suppose that an isometry of $\R^6$
maps $\mathcal P$ into $L^6$. It has the form $u\mapsto Tu+v$ with an
orthogonal transformation $T$ and a vector $v\in\R^6$. For
$p\in\mathcal P$ the vector $2v=(Tp+v)+(T(-p)+v)$ lies in $L^6$, because
$\mathcal P=-\mathcal P$, and therefore $T$ maps $\mathcal P$ into
$L^6$.
Let $b_1,\ldots,b_6$ be the basis of $W$ formed by $(1,0,-1,0,0,0,0)$,
$(0,1,-1,0,0,0,0)$ and the last four standard basis vectors of $\R^7$,
and let $M$ be the matrix with rows $T\iota(b_1),\ldots,T\iota(b_6)$.
Each $b_i$ is a difference of two members of $\iota^{-1}(\mathcal P)$.
For $b_1,b_2$ take opposite first blocks and identical last blocks in
$\iota^{-1}(\mathcal P_1)$, and for the remaining four change a single
sign in $\iota^{-1}(\mathcal P_2)$. Thus the entries of $M$ lie in $L$,
and $MM^{\mathsf T}$ is the Gram matrix of
$b_1,\ldots,b_6$, because $T\iota$ preserves inner products. This Gram
matrix has determinant $3$. Hence $(\det M)^2=3$ and $\sqrt3\in L$.
\end{proof}

For a suitable order of the coordinates, the $112$ vectors of the
Introduction are the roots of $\Phi_7$ outside $\Z^7$, so the $S^6$-flow
obtained from the cover of Bermond, Jackson and Jaeger takes its values
in a root system of type $E_7$. The sets of $12$ and of $40$ vectors
mentioned in the Introduction consist of the vectors of $\R^3$ and of
$\R^5$ with two coordinates $\pm1/\sqrt2$ and all other coordinates $0$;
they are root systems of types $A_3$ and $D_5$.

\Needspace{8\baselineskip}
% Keep reference text explicit for source-based bibliography extractors.

\end{document}